\documentclass[11pt,letterpaper]{amsart}

\usepackage[textwidth=463pt,textheight=660pt,left=77bp,top=85.2bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{url}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,
 urlcolor=adpurple]{hyperref}
\hypersetup{pdftitle={Monochromatic or rainbow triangles in three dimensions},
 pdfauthor={Igor Pak}}

\numberwithin{equation}{section}
\newtheoremstyle{adplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{adblue}{#3})}}}
\theoremstyle{adplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheoremstyle{adremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont\small}{}{\small\bfseries}{.}{.5em}
 {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(\textcolor{adblue}{#3})}}}
\theoremstyle{adremark}

\newcommand{\R}{\mathbb R}
\newcommand{\Sphere}{\mathcal S}
\renewcommand{\S}{\ensuremath{\mathsection}}
\allowdisplaybreaks[2]

\title[Monochromatic or rainbow triangles]{Monochromatic or rainbow triangles in three dimensions}
\author{Igor Pak}
\date{\today}

\begin{document}
\begin{abstract}
We prove that every coloring of three-dimensional Euclidean space contains,
for every prescribed nondegenerate triangle, a congruent copy whose vertices
are either all of the same color or all of different colors.  The set of
colors is arbitrary and can be infinite.  The proof is elementary.  Its two
geometric ingredients are an odd closed sequence obtained by moving among
three concentric circles, and a finite sequence of equal-length steps joining
any two points of a sphere.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Main result}
For a positive integer $d$, write $\R^d$ for $d$-dimensional Euclidean
space.  For $x=(x_1,\ldots,x_d)$ and $y=(y_1,\ldots,y_d)$, write
\[
 x\cdot y=\sum_{j=1}^d x_jy_j,
 \qquad \|x\|=\sqrt{x\cdot x},
 \qquad |XY|=\|X-Y\|.
\]
Thus $|XY|$ denotes the Euclidean distance between points $X$ and $Y$.
Two vectors are \emph{perpendicular} when their dot product is zero.

A \emph{nondegenerate triangle} is a set of three noncollinear points.
Two triangles are \emph{congruent} if their vertices can be matched so that
the three corresponding distances agree.  Thus congruent triangles have the
same size and shape; reflections are allowed.

A \emph{coloring} of $\R^3$ is a function
$\chi:\R^3\to\mathcal K$, where $\mathcal K$ is an arbitrary nonempty set,
called the \emph{set of colors}.  A finite set of points is
\emph{monochromatic} if all its points have the same color.  A triangle is
\emph{rainbow} if its three vertices have pairwise different colors.  Hence
a triangle that is neither monochromatic nor rainbow has exactly two vertex
colors.

\begin{theorem}[Main theorem]\label{thm:main}
Let $T$ be a nondegenerate triangle, let $\mathcal K$ be a nonempty set of
colors, and let $\chi:\R^3\to\mathcal K$ be any coloring.  Then $\R^3$
contains a congruent copy of $T$ that is either monochromatic or rainbow.
\end{theorem}

The set $\mathcal K$ need not be finite or countable, and the coloring
$\chi$ need not be measurable, continuous, or otherwise regular.  All
color deductions in the proof are finite.  Continuity is used only for
elementary functions of lengths and angles.

\subsection{Background and prior work}
We recall the terminology needed to place Theorem~\ref{thm:main} in context.
For a positive integer $r$, an \emph{$r$-coloring} is a coloring whose set
of colors is $\{1,\ldots,r\}$.  A finite configuration
$A\subset\R^d$ is called \emph{Ramsey} if, for every $r$, there exists an
integer $n=n(A,r)$ such that every $r$-coloring of $\R^n$ contains a
monochromatic congruent copy of $A$.  Erd\H{o}s, Graham, Montgomery,
Rothschild, Spencer and Straus initiated Euclidean Ramsey theory in a series
of papers beginning with~\cite{EGMRSS73}; for surveys, see
Graham~\cite{Gra94}.  Among their basic results, every two-coloring of
$\R^3$ contains a monochromatic congruent copy of every three-point
configuration~\cite[Thm.~8]{EGMRSS73}.  Thus Theorem~\ref{thm:main} reduces
to a classical theorem when $|\mathcal K|=2$.

The high-dimensional theory developed rapidly.  Frankl and R\"odl proved
that every triangle is Ramsey~\cite{FR86}.  They later proved the corresponding
statement for every nondegenerate simplex~\cite{FR90}, where a
\emph{nondegenerate $d$-simplex} means a set of $d+1$ points not contained
in an affine hyperplane of dimension less than $d$.  We call a triangle
\emph{acute}, \emph{right}, or \emph{obtuse} when all its angles are less
than $\pi/2$, one angle equals $\pi/2$, or one angle is greater than
$\pi/2$, respectively.  These results allow the ambient dimension to depend on the number
$r$ of colors.  In fixed dimension three, B\'ona proved that every
three-coloring contains a monochromatic copy of every prescribed
$30^\circ$--$60^\circ$--$90^\circ$ triangle~\cite{Bon93}, and B\'ona and
T\'oth extended this to every right triangle~\cite{BT96}.  B\'ona also gave
a twelve-coloring of $\R^3$ with no monochromatic copy of the prescribed
$30^\circ$--$60^\circ$--$90^\circ$ triangle~\cite{Bon93}; this illustrates
why a fixed-dimensional theorem for arbitrarily many colors needs a
conclusion different from monochromaticity alone.

The relevant conclusion is the monochromatic--rainbow alternative.
Following Geh\'er, Sagdeev and T\'oth~\cite{GST25}, a finite configuration
$A$ is called \emph{canonically Ramsey} if there exists an integer
$n_0=n_0(A)$ such that, for every positive integer $r$ and every $n\ge n_0$,
every $r$-coloring of $\R^n$ contains a congruent copy of $A$ that is
monochromatic or rainbow.  Thus the ambient dimension is independent of the
number $r$ of colors.  Some results, including Theorem~\ref{thm:main}, hold
in the stronger form in which the coloring may use an arbitrary set of
colors.

Mao, Ozeki and Wang introduced the Euclidean Gallai--Ramsey problem, which
studies the monochromatic--rainbow alternative in Euclidean space~\cite{MOW22}.
Cheng and Xu proved that every right triangle has the required property already
in $\R^3$ for every finite number of colors, and asked whether the same holds
for all triangles~\cite[Thm.~1.2 and \S5]{CX25}.  Geh\'er, Sagdeev and
T\'oth proved the stronger arbitrary-color statement in $\R^3$ for every
acute triangle~\cite[Thm.~1.2]{GST25}.

For arbitrary triangles, Fang, Ge, Shu, Xu, Xu and Yang proved the
monochromatic--rainbow statement in $\R^4$ for every finite set of colors and asked
whether the dimension could be reduced to three~\cite[Thm.~1.2 and
\S5]{FGSXXY25}.  Ge, Shu, Xu and Yu subsequently proved that every
nondegenerate simplex is canonically Ramsey in some dimension~\cite{GSXY26}.
Very recently, Sagdeev announced the more general high-dimensional statement
that every Ramsey configuration is canonically Ramsey~\cite{Sag26}.
Theorem~\ref{thm:main} is a fixed-dimensional result: it gives a single
argument in $\R^3$ for every triangle and every set of colors.  In particular, it
settles the remaining obtuse-triangle case in dimension three.

The corresponding planar questions remain different.  Shader proved that
every right triangle is Ramsey in $\R^2$ for two colors~\cite{Sha76}, while
the classical conjecture that every non-equilateral triangle is Ramsey in
the plane remains open.  Rauch-M\"uller and Sagdeev recently proved this
conjecture for a new family of triangles and, in the canonical setting,
proved the monochromatic--rainbow conclusion for thirty-six specific
triangles~\cite{RMS26}.  The ambient dimension in Theorem~\ref{thm:main}
cannot be reduced to two for a statement covering all triangles, since a
prescribed equilateral triangle is not Ramsey in the plane
\cite{EGMRSS73,Sha76}.

\subsection{Proof outline}
Assume, for a contradiction, that every congruent copy of $T$ uses exactly
two colors.  Lemma~\ref{lem:odd} produces a small distance $\varepsilon>0$
and an odd closed sequence of copies of~$T$.  This implies a strong color
restriction for points that are at the same prescribed distance from two
differently colored points separated by $\varepsilon$.  Lemma~\ref{lem:sphere}
then shows that any two points on a sphere can be joined by finitely many
steps of length $\varepsilon$.  The color restriction therefore propagates
one color across an entire sphere.  Finally, equal-length steps propagate
that color throughout $\R^3$, giving a contradiction.

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for mild editing by the author,
this paper is fully written by ChatGPT-6 Pro in response to a single
prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.  
}
\smallskip

\section{An odd closed sequence of triangles}

A sequence of points $X_0,X_1,\ldots,X_N$ has $N$ \emph{steps}, one
from $X_i$ to $X_{i+1}$ for each $i=0,\ldots,N-1$. It is \emph{closed}
when $X_N=X_0$. Points in the sequence may be repeated. In the next
lemma, consecutive points are distinct because they belong to a
nondegenerate triangle.

\begin{lemma}
\label{lem:odd}
Let $T$ be a nondegenerate triangle with side lengths $a,b,c>0$.
There exists a real number
\[
 0<\varepsilon<\min\{a,b,c\}
\]
with the following property. Let $A,B\in\R^3$ satisfy
$|AB|=\varepsilon$, let $s$ be any one of $a,b,c$, and let
$X\in\R^3$ satisfy $|XA|=|XB|=s$. Then there are a positive odd
integer $N$ and points
\[
 X_0=X,\ X_1,\ldots,X_N=X
\]
such that, for every $i=0,\ldots,N-1$, both triangles
$AX_iX_{i+1}$ and $BX_iX_{i+1}$ are congruent to $T$.
The number $\varepsilon$ depends only on the side lengths of $T$.
\end{lemma}

\begin{proof}
The construction uses three circles with a common centre, lying in
the plane halfway between $A$ and $B$ and perpendicular to the line
$AB$. We first choose their radii and the angle of each step so that
an odd number of steps returns to the starting point.

\medskip
\noindent\emph{Choosing the radii and angles.}
All angles in this proof are measured in radians, so a full turn is
$2\pi$. For $-1<u<1$, the notation $\arccos u$ denotes the unique
angle in $(0,\pi)$ with cosine $u$.

For a real parameter $z$ with $0\le z<\min\{a^2,b^2,c^2\}$, set
\[
 r_a(z)=\sqrt{a^2-z},\qquad
 r_b(z)=\sqrt{b^2-z},\qquad
 r_c(z)=\sqrt{c^2-z}.
\]
These will be the three circle radii. At $z=0$ they equal $a,b,c$.
The strict triangle inequalities for $a,b,c$, together with continuity
of the square root, allow us to choose a real number
\[
 0<\eta<\tfrac14\min\{a^2,b^2,c^2\}
\]
such that, for every $z$ in the interval $[0,\eta]$,
\begin{align}
 |r_a(z)-r_b(z)|&<c<r_a(z)+r_b(z),\notag\\
 |r_b(z)-r_c(z)|&<a<r_b(z)+r_c(z),\label{eq:inequalities}\\
 |r_c(z)-r_a(z)|&<b<r_c(z)+r_a(z).\notag
\end{align}
To justify this choice, each of these finitely many strict inequalities
holds at zero, and therefore continues to hold in a sufficiently small
interval starting at zero.

For $0\le z\le\eta$, define
\begin{align*}
 \theta_{ab}(z)&=
 \arccos\!\left(\frac{r_a(z)^2+r_b(z)^2-c^2}
 {2r_a(z)r_b(z)}\right),\\
 \theta_{bc}(z)&=
 \arccos\!\left(\frac{r_b(z)^2+r_c(z)^2-a^2}
 {2r_b(z)r_c(z)}\right),\\
 \theta_{ca}(z)&=
 \arccos\!\left(\frac{r_c(z)^2+r_a(z)^2-b^2}
 {2r_c(z)r_a(z)}\right).
\end{align*}
The cosine rule says that two vectors of lengths $r,u$ meeting at
angle $\theta$ have endpoints at squared distance
$r^2+u^2-2ru\cos\theta$. Thus $\theta_{ab}(z)$ is the angle needed
for a step of length $c$ between the circles of radii $r_a(z)$ and
$r_b(z)$. The other two definitions have the same interpretation.
Inequalities~\eqref{eq:inequalities} ensure that each fraction lies
strictly between $-1$ and $1$. The three angles are consequently
well defined, lie in $(0,\pi)$, and depend continuously on $z$.

Let
\[
 S(z)=\theta_{ab}(z)+\theta_{bc}(z)+\theta_{ca}(z).
\]
At $z=0$, the three terms are the three angles of $T$, so $S(0)=\pi$.
We next show that
\begin{equation}
 S(z)>\pi\qquad\text{for every }0<z\le\eta.
 \label{eq:angle-increase}
\end{equation}
Fix such a $z$. The numbers $r_a(z),r_b(z),r_c(z)$ are themselves
the side lengths of a nondegenerate triangle: for example,
$r_a(z)+r_b(z)>c>r_c(z)$, and the other two sums satisfy the
corresponding inequalities. Denote the angles opposite these three
sides by $\phi_a,\phi_b,\phi_c$, respectively. Their sum is $\pi$.
Since $c^2=r_c(z)^2+z$, the cosine rule gives
\[
 \cos\theta_{ab}(z)
 =\cos\phi_c-\frac{z}{2r_a(z)r_b(z)}
 <\cos\phi_c.
\]
Cosine is strictly decreasing on $(0,\pi)$, so
$\theta_{ab}(z)>\phi_c$. The corresponding comparisons give
$\theta_{bc}(z)>\phi_a$ and $\theta_{ca}(z)>\phi_b$.
Adding proves~\eqref{eq:angle-increase}.

\medskip
\noindent\emph{Making an odd number of steps close up.}
Choose an odd integer $q\ge3$ so large that
\[
 \frac{\pi}{q}<S(\eta)-\pi.
\]
The function $S$ is continuous, starts at $\pi$, and at $\eta$ exceeds
$\pi+\pi/q$. The intermediate value theorem, which says that a
continuous function takes every value between two of its values,
therefore gives a number $z_0\in(0,\eta)$ with
\begin{equation}
 S(z_0)=\pi+\frac{\pi}{q}.
 \label{eq:closing-angle}
\end{equation}
Set
\[
 t=\sqrt{z_0},\qquad \varepsilon=2t.
\]
The choice of $\eta$ gives $0<\varepsilon<\min\{a,b,c\}$.
This fixes $\varepsilon$ using only $a,b,c$.

Now let $A,B$ be any points with $|AB|=\varepsilon$. By translating
and rotating coordinates, we may write
\[
 A=(0,0,t),\qquad B=(0,0,-t).
\]
For $s\in\{a,b,c\}$, the points at distance $s$ from both $A$ and $B$
form the circle
\[
 \mathcal C_s=
 \bigl\{(r_s(z_0)\cos\psi,r_s(z_0)\sin\psi,0):\psi\in\R\bigr\}.
\]
Indeed, subtracting the two squared distance equations shows that the
third coordinate is zero; either equation then gives squared radius
$s^2-t^2$. The parameter $\psi$ specifies the angle around the circle.
If two side lengths of $T$ are equal, the corresponding circles coincide;
the construction still uses their indicated places in the sequence.

First take a starting point $X$ on $\mathcal C_a$. Beginning at $X$,
move successively through the circles
\[
 \mathcal C_a,\ \mathcal C_b,\ \mathcal C_c,\ \mathcal C_a,\ldots
\]
and repeat this order. At each step increase $\psi$ as follows:
\[
\begin{array}{c|c|c}
 \text{step}&\text{increase in }\psi&\text{distance between the points}\\ \hline
 \mathcal C_a\text{ to }\mathcal C_b&\theta_{ab}(z_0)&c\\
 \mathcal C_b\text{ to }\mathcal C_c&\theta_{bc}(z_0)&a\\
 \mathcal C_c\text{ to }\mathcal C_a&\theta_{ca}(z_0)&b
\end{array}
\]
The last column follows directly from the definitions of the angles.
For example, if $U\in\mathcal C_a$ and $V\in\mathcal C_b$ are
consecutive points, then
\[
 |UV|^2=r_a(z_0)^2+r_b(z_0)^2
       -2r_a(z_0)r_b(z_0)\cos\theta_{ab}(z_0)=c^2.
\]
Also $|AU|=|BU|=a$ and $|AV|=|BV|=b$. Hence both $AUV$ and
$BUV$ have side lengths $a,b,c$ and are congruent to $T$.
The other two types of step give the same conclusion.

Every three steps increase $\psi$ by $S(z_0)$. After $3q$ steps the
circle label returns to $a$, and the total increase is
\[
 qS(z_0)=(q+1)\pi
        =2\pi\left(\frac{q+1}{2}\right).
\]
Since $q$ is odd, $(q+1)/2$ is an integer. Thus the final point is
exactly $X$, and the number $N=3q$ of steps is odd.
Starting instead with the order
$\mathcal C_b,\mathcal C_c,\mathcal C_a$ or
$\mathcal C_c,\mathcal C_a,\mathcal C_b$ proves the assertion for
the other starting circles. Consecutive points are distinct because
their distance is one of the positive numbers $a,b,c$. Repetition of
nonconsecutive points is permitted, as required by the statement.
\end{proof}

\section{Equal-length steps on a sphere}

For a point $P\in\R^3$ and a real number $s>0$, write
\[
 \Sphere_s(P)=\{X\in\R^3:|XP|=s\}
\]
for the \emph{sphere} with centre $P$ and radius $s$. This denotes
the surface, not the solid ball. A plane through $P$ cuts the sphere
in a circle of radius $s$, called a \emph{great circle}.

\begin{lemma}
\label{lem:sphere}
Let $P\in\R^3$ and let $s,h$ be real numbers with $0<h<s$.
For any two points $U,V\in\Sphere_s(P)$, there are a nonnegative
integer $m$ and points $Y_0,\ldots,Y_m\in\Sphere_s(P)$ such that
\[
 Y_0=U,\qquad Y_m=V,\qquad
 |Y_{i+1}Y_i|=h\quad(0\le i<m).
\]
When $U=V$, one may take $m=0$.
\end{lemma}

\begin{proof}
Translate coordinates so that $P=0$. We first show that any two
distinct points $U,V$ on the sphere with $|UV|<h$ can be joined
by \emph{two} steps of length $h$, staying on the sphere.

Put
\[
 d=|UV|,\qquad M=\frac{U+V}{2},\qquad
 \rho=\|M\|=\sqrt{s^2-d^2/4}.
\]
Here $0<d<h<s$, so $\rho>0$. Expanding the dot products, using
$\|U\|=\|V\|=s$, gives
\[
 M\cdot(U-V)=0,\qquad M\cdot U=\rho^2.
\]
Consider the plane
\[
 H=\{W\in\R^3:W\cdot(U-V)=0\}.
\]
It passes through $0$ and $M$ and is perpendicular to $U-V$.
Every $W\in H$ is equidistant from $U$ and $V$, since
\[
 |WU|^2-|WV|^2=-2W\cdot(U-V)=0.
\]
The intersection of $H$ with the sphere is a great circle. It contains
the two opposite points
\[
 W_+=\frac{s}{\rho}M,
 \qquad W_-=-\frac{s}{\rho}M.
\]
The first is closer than $h$ to $U$, because
\[
 |W_+U|^2=2s(s-\rho)
 =\frac{s\,d^2}{2(s+\rho)}<d^2<h^2.
\]
The second is farther than $h$ from $U$, because
\[
 |W_-U|^2=2s(s+\rho)>2s^2>h^2.
\]
Move along either semicircle in $H$ from $W_+$ to $W_-$.
Distance to $U$ varies continuously, so the intermediate value
theorem supplies a point $W$ on this semicircle with $|WU|=h$.
Since $W\in H$, it also satisfies $|WV|=h$. Thus $U,W,V$ is the
required two-step sequence, with all three points on the sphere.

To join arbitrary distinct $U,V$ on the sphere, choose a great circle
containing them. Such a circle comes from a plane through $0,U,V$;
if $U$ and $V$ are opposite, choose any plane through their line.
Take an arc joining them of length at most $\pi s$, choosing either
semicircle for opposite points. Choose a positive integer
$n>\pi s/h$ and divide this arc into $n$ equal pieces. The straight
distance between the endpoints of each piece is at most its arc
length, and is therefore less than $h$. Replace each piece by the
two-step sequence just constructed. This gives $2n$ steps of length
exactly $h$. When $U=V$, no steps are needed.
\end{proof}

\section{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix a nondegenerate triangle $T$, a nonempty set of colors
$\mathcal K$, and a coloring $\chi:\R^3\to\mathcal K$.
Suppose that no copy of $T$ is monochromatic or rainbow.
Consequently every copy of $T$ has exactly two vertex colors.
Write $a,b,c$ for the side lengths of $T$, and fix the number
$\varepsilon$ supplied by Lemma~\ref{lem:odd}. In particular,
$0<\varepsilon<s$ for each $s\in\{a,b,c\}$.

\medskip
\noindent\emph{Step 1: a restriction imposed by two different colors.}
We will show that whenever points $A,B,X\in\R^3$ and a length
$s\in\{a,b,c\}$ satisfy
\[
 |AB|=\varepsilon,\qquad \chi(A)\ne\chi(B),\qquad
 |XA|=|XB|=s,
\]
then
\begin{equation}
 \chi(X)\notin\{\chi(A),\chi(B)\}.
 \label{eq:color-exclusion}
\end{equation}
Put $\alpha=\chi(A)$ and $\beta=\chi(B)$, so $\alpha\ne\beta$.
Lemma~\ref{lem:odd} supplies a closed sequence
$X_0=X,X_1,\ldots,X_N=X$ with $N$ odd, such that both
$AX_iX_{i+1}$ and $BX_iX_{i+1}$ are copies of $T$ at each step.

If $\chi(X_i)=\alpha$, the triangle $AX_iX_{i+1}$ cannot be
monochromatic, so $\chi(X_{i+1})\ne\alpha$. The triangle
$BX_iX_{i+1}$ cannot be rainbow, so $\chi(X_{i+1})$ must be
$\alpha$ or $\beta$. It must therefore be $\beta$. Interchanging
$A$ and $B$ shows that a color $\beta$ must be followed by
$\alpha$. Hence, if $X_0$ had either of these colors, they would
alternate along the whole sequence. An odd number of steps would
then give $X_N$ a different color from $X_0$, contrary to
$X_N=X_0$. This proves~\eqref{eq:color-exclusion}.

\medskip
\noindent\emph{Step 2: two points of the same color give a sphere of that color.}
Let $P,Q\in\R^3$ satisfy $|PQ|=s\in\{a,b,c\}$ and
$\chi(P)=\chi(Q)=\gamma$, where $\gamma\in\mathcal K$ is their
common color. We show that every point of $\Sphere_s(P)$ has
color $\gamma$.

Take $U,V\in\Sphere_s(P)$ with $|UV|=\varepsilon$ and
$\chi(U)=\gamma$. If $\chi(V)\ne\gamma$, apply Step~1 with
$A=U$, $B=V$, and $X=P$. The required equal distances are
$|PU|=|PV|=s$. Conclusion~\eqref{eq:color-exclusion} would give
$\chi(P)\ne\chi(U)$, a contradiction. We have proved that
\begin{equation}
 \begin{gathered}
 U,V\in\Sphere_s(P),\quad |UV|=\varepsilon,\quad
 \chi(U)=\gamma\\
 \Longrightarrow\quad \chi(V)=\gamma.
 \end{gathered}
 \label{eq:sphere-step}
\end{equation}
The point $Q$ lies on $\Sphere_s(P)$ and already has color
$\gamma$. Since $0<\varepsilon<s$, Lemma~\ref{lem:sphere}, with
$h=\varepsilon$, joins $Q$ to any specified point of this sphere
by finitely many steps of length $\varepsilon$.
Applying~\eqref{eq:sphere-step} at each step proves that the entire
sphere has color $\gamma$. The argument applies to \emph{every}
pair of points of the same color at a distance $s\in\{a,b,c\}$.

\medskip
\noindent\emph{Step 3: the color spreads to all of space.}
Choose any copy of $T$. It uses exactly two colors, so two of its
vertices, say $P,Q$, have the same color $\gamma$.
Their distance $s=|PQ|$ is one of $a,b,c$. Step~2 makes
$\Sphere_s(P)$ entirely of color $\gamma$.

We first explain why every point $Z\in\R^3$ can be reached from
$P$ by finitely many steps of length exactly $s$. If $Z=P$, no
steps are needed. Otherwise divide the segment from $P$ to $Z$
into finitely many positive-length pieces, each of length at most
$2s$. For endpoints $D,E$ of one such piece, put
$d_0=|DE|$, so $0<d_0\le2s$, and choose a vector $e$ of norm one
perpendicular to $E-D$. The point
\[
 F=\frac{D+E}{2}+\sqrt{s^2-d_0^2/4}\,e
\]
satisfies $|DF|=|FE|=s$, by the Pythagorean theorem. Replacing
each piece $DE$ by the two steps $D,F,E$ gives, for some nonnegative
integer $m$, a finite sequence
\[
 Z_0=P,\ Z_1,\ldots,Z_m=Z,
 \qquad |Z_{i+1}Z_i|=s\quad(0\le i<m).
\]
If $Z=P$, its color is already $\gamma$. Otherwise $m\ge1$, and
we follow the sequence. The point $Z_1$ belongs to the
already monochromatic sphere $\Sphere_s(P)$, so it has color
$\gamma$. Suppose that $1\le i<m$ and that $Z_{i-1}$ and $Z_i$
both have color $\gamma$. Applying Step~2 to the pair
$Z_i,Z_{i-1}$ shows that $\Sphere_s(Z_i)$ has color $\gamma$.
Since $Z_{i+1}$ lies on this sphere, it too has color $\gamma$.
Induction gives $\chi(Z)=\gamma$. The point $Z$ was arbitrary,
so every point of $\R^3$ has color $\gamma$.

The chosen copy of $T$ is therefore monochromatic, contradicting
the assumption at the beginning of the proof. This proves the theorem.
\end{proof}

\end{document}